\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[width=155mm,height=234mm,headheight=14pt,headsep=15pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{26,65,101}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Littlewood-Paley inequalities for arbitrary intervals in Cantor spectra},
pdfsubject={Fourier analysis on singular measures}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,d}
\newcommand{\eps}{\varepsilon}
\newcommand{\cD}{\mathcal D}
\newcommand{\cI}{\mathcal I}
\newcommand{\cP}{\mathcal P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cS}{\mathcal S}
\newcommand{\cV}{\mathcal V}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\wk}{1,\infty}
\newcommand{\1}{\mathbf 1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\supp}{supp}
\allowdisplaybreaks[2]
\title[Littlewood--Paley inequalities for Cantor spectra]{Littlewood--Paley inequalities for arbitrary intervals in Cantor spectra}
\date{}
\begin{document}
\begin{abstract}
We study projections onto intervals of consecutive frequencies in the
increasing enumeration of a two-digit Cantor spectrum. For arbitrary
disjoint intervals the square function is bounded on \(L^p\) for
\(2\le p<\infty\), and the adjoint satisfies a weak \(L^1\) estimate.
If each binary frequency level meets at most \(M\) intervals, the optimal
uniform upper bound for \(1<p<2\) has order \(M^{\frac1p-\frac12}\).
We obtain two-sided estimates for partitions and a sharp
blockwise H\"older multiplier theorem, including failure at the critical
exponent for \(p\ne2\). The proof combines a decomposition at the two
endpoints of each interval with orthogonality on spatial cylinders.
The interval estimates also hold for a class of Cantor--Moran measures
with unbounded bases.
\end{abstract}
\maketitle

\section{Introduction and results}\label{sec:intro}

The canonical spectrum of the quarter Cantor measure starts at \(0\)
and continues with \(1,4,5,16,17,20,21,\ldots\).
Retaining the first \(2^j\) frequencies respects the product structure
of the Dirichlet kernel. A projection onto a consecutive string such as
the frequencies with indices \(5\) through \(12\) cuts through two
levels. We ask how the square function changes when the cuts are made
at arbitrary indices, with no restriction on the lengths of the strings.

The classical result of Rubio de Francia \cite{Rubio} gives a uniform
one-sided square function estimate for disjoint intervals on the real
line. Osipov \cite{Osipov} proved the corresponding Walsh inequality,
and Tselishchev \cite{Tsel} treated arbitrary Vilenkin systems.
Our interval decomposition follows the binary organization used in the
Walsh argument. Here every nonconstant exponential has a phase depending on the tail
of the spatial digits. In particular, even the first nonconstant
exponential varies inside each first-generation cylinder. The proof
must control the kernel outside a cylinder while summing many different
oscillations inside it.

The exponential basis of Jorgensen and Pedersen \cite{JP} and the
summation results of Strichartz \cite{Str} provide the fractal setting.
For related maximal estimates for level sums see Tang and Wu
\cite{TW} and Ai, Jiang and Lei \cite{AJL}. We treat simultaneous
projections onto disjoint intervals. This gives bounds for all fixed
partial sums. The maximal operator over arbitrary truncations poses a
separate question.

\subsection{The measures and the order on the spectrum}
Let \(q_i\ge4\) be even integers, \(Q_0=1\) and
\(Q_j=q_1\cdots q_j\). Write \(\mu\) for the law of
\begin{equation}\label{eq:coding}
 x=\sum_{i=1}^{\infty}\frac{\omega_i}{2Q_{i-1}},
 \qquad \mathbb P(\omega_i=0)=\mathbb P(\omega_i=1)=\tfrac12,
\end{equation}
where the digits are independent. Set \(K=\supp\mu\). For \(n\in\N_0\)
let \(n_j\in\{0,1\}\) be its binary digits, so that \(n=\sum_{j\ge0}n_j2^j\).
Define
\begin{equation}\label{eq:lambda}
 \lambda_n=\sum_{j\ge0}n_j b_{j+1}Q_j,\qquad
 \Lambda=\{\lambda_n:n\in\N_0\},\qquad e_\xi(x)=\exp(2\pi i\xi x).
\end{equation}
The \(b_i\) are positive odd integers. We work under either of the
following assumptions.
\begin{itemize}
\item[(F)] The base is fixed, \(q_i=q\), and \(1\le b_i\le q-3\).
\item[(M)] The bases may vary and \(1\le b_i\le\frac{q_i}{4}\).
\end{itemize}
In (F) we have \(\mu=\mu_{q,\{0,q/2\}}\). Taking \(q=4\) gives the
canonical example. In (M) the bases need no common upper bound.
Both hypotheses give
\(\sum_{i=1}^{j}b_iQ_{i-1}\le Q_j-1\).
Comparison at the highest differing digit therefore shows that
\(\lambda_n\) is strictly increasing. We prove completeness below.

All intervals of indices are finite, nonempty strings of consecutive
integers in \(\N_0\), with both endpoints included. By monotonicity they
correspond exactly to nonempty intersections of \(\Lambda\) with bounded
real intervals. Put
\[
 \widehat f_\mu(\xi)=\int_K f(x)\overline{e_\xi(x)}\dd\mu(x),\qquad
 P_I f=\sum_{n\in I}\widehat f_\mu(\lambda_n)e_{\lambda_n},\qquad
 G_{\cI} f=\biggl(\sum_{I\in\cI}|P_I f|^2\biggr)^{\frac12}.
\]
All spatial norms refer to \(\mu\). We write
\(\norm{g}_{\wk}=\sup_{u>0}u\mu\{|g|>u\}\).
Constants in (F) may depend on \(q\), and those in (M) are uniform
in the bases. In both cases they are uniform in the allowed frequency
digits. Dependence on exponents is understood.

\begin{theorem}[Disjoint intervals]\label{thm:rubio}
For every finite family \(\cI\) of pairwise disjoint intervals,
\begin{equation}\label{eq:rubio}
 \norm{G_{\cI}f}_p\le C_p\norm f_p,\qquad 2\le p<\infty .
\end{equation}
The synthesis operator satisfies
\begin{equation}\label{eq:weak}
 \biggl\|\sum_{I\in\cI}P_I g_I\biggr\|_{\wk}
 \le C\biggl\|\biggl(\sum_{I\in\cI}|g_I|^2\biggr)^{\frac12}\biggr\|_1 .
\end{equation}
For \(1<p\le2\) the corresponding strong synthesis estimate holds
with \(L^p\) on both sides. The square function estimate extends to
countable families.
\end{theorem}

To measure the cost of subdividing a frequency level, set
\[
 B_{-1}=\{0\},\qquad B_j=[2^j,2^{j+1}-1]\quad(j\ge0),\qquad
 M(\cI)=\sup_{j\ge-1}\#\{I\in\cI:I\cap B_j\ne\varnothing\}.
\]
Write \(u_+=\max(u,0)\), and let \(p'\) denote the conjugate exponent.

\begin{theorem}[Sharp bounds for subdivisions]\label{thm:cuts}
Let \(1<p<\infty\) and \(M\ge1\). If the intervals in \(\cI\) are
pairwise disjoint and \(M(\cI)\le M\), then
\begin{equation}\label{eq:upper}
 \norm{G_{\cI}f}_p\le C_p M^{(\frac1p-\frac12)_+}\norm f_p .
\end{equation}
If \(\cI\) partitions \(\N_0\), we also have
\begin{equation}\label{eq:lower}
 \norm f_p\le C_p M^{(\frac12-\frac1p)_+}\norm{G_{\cI}f}_p .
\end{equation}
Both powers are optimal as uniform bounds over these partitions,
already for the quarter Cantor measure.
\end{theorem}

In particular the partition into \(B_j\) gives the usual two-sided
Littlewood--Paley inequality. A bounded number of arbitrary cuts per
level preserves this equivalence. Taking one interval gives
\(\sup_N\norm{P_{[0,N-1]}f}_p\le C_p\norm f_p\).
For \(1<p<2\), the best constant for at most \(M\) disjoint intervals
in total also has order \(M^{\frac1p-\frac12}\).

\subsection{A sharp multiplier consequence}
Write \(T_m e_{\lambda_n}=m(\lambda_n)e_{\lambda_n}\) on exponential
polynomials. In (F), for \(0<\alpha\le1\) put
\[
 \cA_\alpha(m)=\norm m_\infty+
 \sup_{j\ge0}\ \sup_{\substack{n,k\in B_j\\ n\ne k}}
 \frac{q^{j\alpha}|m(\lambda_n)-m(\lambda_k)|}
      {|\lambda_n-\lambda_k|^\alpha}.
\]
An empty supremum contributes zero. Jumps between levels are unrestricted.

\begin{theorem}[Critical regularity]\label{thm:holder}
Assume (F), let \(1<p<\infty\), \(p\ne2\), and put
\[
 s_q=\frac{\log 2}{\log q},\qquad d_p=\biggl|\frac1p-\frac12\biggr|.
\]
The bound \(\norm{T_m f}_p\le C_{p,q,\alpha}\cA_\alpha(m)\norm f_p\)
holds for the whole class if and only if
\begin{equation}\label{eq:critical}
                    \alpha>s_qd_p .
\end{equation}
At equality a single real symbol with finite \(\cA_\alpha\) defines an
unbounded multiplier on \(L^p\). For \(p=2\), boundedness of the symbol
suffices.
\end{theorem}

For \(q=4\) and \(p=4\) the threshold is \(\frac18\). We also obtain
a variation multiplier result of Coifman--Rubio de Francia--Semmes type
\cite{CRS}. The variation there is taken in the symbol along a level.
It is distinct from variation in the truncation parameter of the
Fourier partial sums.

\section{Localization and oscillation on cylinders}\label{sec:kernel}

Let \(\cD_j\) be the partition into cylinders determined by the first
\(j\) spatial digits, with \(\cD_0=\{K\}\). Write \(C_j(x)\) for the
member containing \(x\). The left endpoint of \(C\in\cD_j\) is
\(x_C=\sum_{i\le j}\omega_i/(2Q_{i-1})\), and
\[
 \mu(C)=2^{-j},\qquad \operatorname{diam}C=\frac{\delta_j}{Q_j},
 \qquad
 \delta_j=\frac12\sum_{i>j}\frac{Q_j}{Q_{i-1}}\in[\tfrac12,\tfrac23].
\]
The two children are separated because \(\delta_i/q_i\le\frac16\).
This also proves uniqueness of the coding. Denote the level kernel by
\begin{equation}\label{eq:D}
 D_j(x,y)=\sum_{n<2^j}e_{\lambda_n}(x-y)
   =2^j\prod_{i=1}^{j}F_i(x,y),\qquad
 F_i(x,y)=\tfrac12\bigl(1+e_{b_iQ_{i-1}}(x-y)\bigr).
\end{equation}
The empty product gives \(D_0=1\).

\begin{lemma}[Conditional orthogonality]\label{lem:local}
For \(C\in\cD_j\) and distinct nonnegative multiples \(t,t'\) of \(2^j\),
\[
 \int_C e_{\lambda_t-\lambda_{t'}}\dd\mu=0.
\]
For \(0\le k<2^j\) one has \(\lambda_{t+k}=\lambda_t+\lambda_k\).
\end{lemma}
\begin{proof}
The lowest differing binary digit has position \(h\ge j\), counted
from zero. Thus \(\lambda_t-\lambda_{t'}=Q_h l\) for an odd integer
\(l\), since every base is even and \(b_{h+1}\) is odd. On \(C\) the
digit \(\omega_{h+1}\) is still fair and independent of all other free
digits. Its contribution to the conditional average is
\((1+e^{\pi i l})/2=0\). The addition formula follows because the
binary supports are disjoint.
\end{proof}

We will need a bound in which the supremum is taken separately on
each cylinder, before summation. This order of operations allows a
different oscillatory polynomial to be tested on every cylinder.

\begin{lemma}[Kernel bounds]\label{lem:kernel}
There are \(C_0<\infty\) and \(0<\kappa<1\) such that
\begin{align}
 \sum_{C\in\cD_j}\mu(C)\sup_{x\in C}|D_j(x,y)|
   &\le C_0, \label{eq:sup}\\
 \int_{K\setminus C_k(y)}|D_j(x,y)|\dd\mu(x)
   &\le C_0\kappa^{j-k} &&(0\le k\le j),\label{eq:tail}\\
 \int_K |D_j(x,y)-D_j(x,y')|\dd\mu(x)
   &\le C_0\frac{Q_j}{Q_k}
     &&(j\le k,\ y'\in C_k(y)).\label{eq:smooth}
\end{align}
All three estimates hold with the variables interchanged.
\end{lemma}

\begin{proof}
Fix \(y\) with digits \(\zeta_i\). Put
\(u_i(x)=Q_i(x-x_{C_i(x)})\), \(z_i=(u_i(x)-u_i(y))/\delta_i\).
The calculation below also permits a prescribed terminal tail
\(u_j(x)=t\) anywhere in \([0,\delta_j]\) after the first \(j\) digits.
Earlier tails are then computed by the same recursion. Write
\[
 a_i=\frac{\pi b_i\delta_i}{q_i},\qquad
 \theta_i=\frac{\delta_i}{q_i\delta_{i-1}},\qquad
 \delta_{i-1}=\frac12+\frac{\delta_i}{q_i}.
\]
The digits preceding \(i\) contribute integers to the phase in
\(e_{b_iQ_{i-1}}\). The current digit contributes a half-integer at
a mismatch. Consequently
\[
\begin{array}{c|c|c}
 & |F_i| & z_{i-1}\\ \hline
 \omega_i=\zeta_i & \cos(a_i|z_i|) & \theta_i z_i\\
 \omega_i\ne\zeta_i & \sin(a_i|z_i|)&
 \theta_i z_i+(1-2\zeta_i)(1-\theta_i).
\end{array}
\]
Bounds \(a_i\le A<\pi/2\), \(\theta_i\le\theta\) hold with
\[
 (A,\theta)=
 \begin{cases}
  \bigl(\frac{\pi(q-3)}{2(q-1)},\frac1q\bigr)&\text{in (F)},\\
  \bigl(\frac{\pi}{6},\frac14\bigr)&\text{in (M)}.
 \end{cases}
\]
In (M) we used
\(\theta_i=\delta_i/(q_i/2+\delta_i)\le1/4\).

For a nonnegative function \(g\) on \([-1,1]\) let
\[
 L_i g(z)=\cos(a_i|z|)g(\theta_i z)
  +\sin(a_i|z|)g\bigl(\theta_i z+(1-2\zeta_i)(1-\theta_i)\bigr).
\]
Set \(c=\pi/2\), \(w(z)=\min(c|z|,1)\). We claim
\begin{equation}\label{eq:contraction}
 L_i\1\le\1+w,\qquad L_iw\le\kappa w,\qquad
 \kappa=\max\biggl\{\theta+\frac Ac,\ \sin A+c\theta\cos A\biggr\}<1.
\end{equation}
Indeed, for \(u=|z|\) we have
\(L_iw(z)\le c\theta u\cos(a_i u)+\sin(a_i u)\).
When \(cu\le1\) this gives the first term in the maximum. Otherwise
use \(u\le1\) and the monotonicity of
\(v\mapsto\sin v+c\theta\cos v\) on \([0,A]\). In both models
\[
 c\theta<\tan\biggl(\frac{\pi/2-A}{2}\biggr)
       =\frac{\cos A}{1+\sin A}<\cot A .
\]
For (F) this follows from \(\pi/(2q)<\tan(\pi/(2(q-1)))\),
and for (M) from \(\pi/8<\tan(\pi/6)\). This proves both
monotonicity and the strict upper bound for the second term.
Direct substitution gives \(\theta+A/c<1\). Finally
\(\sin(a_i u)\le w(z)\), as needed.

For any consecutive range \(h,\ldots,j\), summing first over
\(\omega_h\), then over \(\omega_{h+1}\), and so forth, gives
\begin{equation}\label{eq:segment}
 \sum_{\omega_h,\ldots,\omega_j}\prod_{i=h}^j|F_i|
 = (L_j\cdots L_h\1)(z_j)
 \le 1+\frac{1}{1-\kappa}=:C_1 .
\end{equation}
The bound holds for every prescribed terminal tail. If the first
mismatch occurs at \(i\le k\), the digits up to \(i\) are prescribed.
Discarding the earlier factors and bounding the mismatch by \(w(z_i)\)
gives an upper bound \((L_j\cdots L_{i+1}w)(z_j)\le\kappa^{j-i}\)
after summation over the free digits. Sum over \(i\le k\) and average
the terminal tail. The factor \(2^j\) in \eqref{eq:D} cancels the
cylinder mass, proving \eqref{eq:tail}.

To prove \eqref{eq:sup}, write
\(H_C(t)=2^{-j}D_j(x_C+t/Q_j,y)\) for \(0\le t\le\delta_j\).
Equation \eqref{eq:segment} gives \(\sum_C|H_C(0)|\le C_1\).
Differentiating a single factor \(F_i\) costs at most
\(\pi b_i Q_{i-1}/Q_j\). With this factor omitted, the sum of the
remaining product of absolute values over the \(j\) digits is at most
\(2C_1^2\). Indeed, sum first over digits \(1,\ldots,i-1\) using
\eqref{eq:segment}, then over the two choices at \(i\), then over
\(i+1,\ldots,j\). Hence for every \(t\)
\[
 \sum_C |H_C'(t)|\le
  2\pi C_1^2\sum_{i=1}^j\frac{b_iQ_{i-1}}{Q_j}
 \le 2\pi C_1^2 .
\]
Integrating in \(t\) proves the asserted sum of suprema.

Finally telescope the difference between the two products at \(y,y'\).
The changed factor costs at most \(\pi b_i Q_{i-1}|y-y'|\).
The same omitted-factor bound applies since the factors before and
after \(i\) may use different fixed second arguments. Integration gives
\(C Q_j|y-y'|\le C Q_j/Q_k\), which proves \eqref{eq:smooth}.
Hermitian symmetry gives the other estimates.
\end{proof}

\begin{corollary}\label{cor:density}
The exponentials in \eqref{eq:lambda} form an orthonormal basis of
\(L^2(\mu)\). The level sums \(P_{[0,2^j-1]}f\) converge uniformly to
\(f\) on \(K\) for \(f\in C(K)\). Exponential polynomials are dense in
\(L^p(\mu)\) for \(1\le p<\infty\).
\end{corollary}
\begin{proof}
Lemma~\ref{lem:local} at \(j=0\) gives orthonormality, so the level
kernel integrates to one. In the reconstruction error split the
integral of \(D_j(x,y)(f(y)-f(x))\) at \(C_k(x)\). Its absolute value
is bounded by \(C_0\) times the modulus of continuity of \(f\) at
\(\delta_k/Q_k\), plus \(2C_0\kappa^{j-k}\norm f_\infty\). First let
\(j\to\infty\), then \(k\to\infty\). Density of continuous functions
gives the conclusions.
\end{proof}

\section{Synthesis of arbitrary intervals}\label{sec:synthesis}

We first record a cancellation criterion in which the input vector is
fixed before integration. This distinction matters since the individual
kernel entries can have unrelated modulations.

\begin{lemma}\label{lem:cz}
Let \(U\) have a bounded kernel \(A(x,y):H_1\to H_2\) between
finite-dimensional Hilbert spaces, and let its \(L^2\) norm be at most
one. Assume that for each cylinder \(C\), \(y,y'\in C\) and \(v\in H_1\),
\begin{equation}\label{eq:integrated}
 \int_{K\setminus C}\norm{(A(x,y)-A(x,y'))v}_{H_2}\dd\mu(x)
 \le L\norm{v}_{H_1}.
\end{equation}
Then \(U\) maps \(L^1(H_1)\) to weak \(L^1(H_2)\) with a bound depending
only on \(L\). It is bounded on the corresponding \(L^p\) spaces for
\(1<p\le2\).
\end{lemma}
\begin{proof}
For \(u\ge\norm f_1\), \(u>0\), take the maximal cylinders on which
the average of \(\norm f\) exceeds \(u\). They are disjoint and their
union \(E\) has measure at most \(\norm f_1/u\). Each selected cylinder
has average at most \(2u\), by comparison with its parent. Replace \(f\)
there by its vector average to get \(g\). Martingale convergence for
the cylinder filtration gives \(\norm g_\infty\le2u\), so
\(\norm g_2^2\le2u\norm f_1\).
Write \(f-g=\sum_C h_C\) with \(\int_C h_C\dd\mu=0\) and
\(\sum_C\norm{h_C}_1\le2\norm f_1\).
For \(y_C\in C\), subtract \(A(x,y_C)\) under the integral defining
\(Uh_C\) and use \eqref{eq:integrated} with \(v=h_C(y)\). This yields
\(\int_{K\setminus E}\norm{U(f-g)}\dd\mu\le2L\norm f_1\).
Chebyshev's inequality for the two parts proves the weak estimate.
For \(u<\norm f_1\) use \(\mu(K)=1\). Marcinkiewicz interpolation
gives the strong bounds.
\end{proof}

\subsection{Splitting an interval at its two endpoints}
Write \(\eps_j(t)\) for the \(j\)-th binary digit of an index \(t\).
For \(I=[a,b]\) with \(a<b\), let \(d\) be the highest binary place
where the endpoints differ. Thus \(\eps_d(a)=0\), \(\eps_d(b)=1\).
Split \(I\) into
two parts according to the digit in position \(d\). The lower part has
anchor \(a\), and the upper part has
anchor \(b\). In the lower part retain the singleton \(\{a\}\).
For each \(j<d\) with \(\eps_j(a)=0\), take the indices agreeing with \(a\)
above \(j\), with digit \(1\) at \(j\) and arbitrary lower digits.
They form one interval \([t,t+2^j-1]\) with \(2^j\mid t\).
In the upper part retain \(\{b\}\) and use the same rule with \(\eps_j(b)=1\)
changed to \(0\). Each index other than an anchor belongs to the piece specified by its
highest differing digit. For \(a=b\) use just one
anchor and its singleton.

For example, the anchored parts of \([5,12]\) are
\[
  \{5\}\cup[6,7],\qquad \{12\}\cup[8,11].
\]
The rule can also produce a length-one interval at \(j=0\), distinct
from the anchor itself. For any anchor \(c_s\) and selected scale \(j\)
write \(t_{sj}\) for the corresponding start and put
\[
 u_{sj}=\lambda_{t_{sj}},\qquad
 v_{sj}=\lambda_{c_s}-u_{sj},\qquad |v_{sj}|<Q_{j+1}.
\]
The bound follows because the anchor and the start agree above \(j\).
Lemma~\ref{lem:local} gives the exact identity
\begin{equation}\label{eq:modulation}
 P_{[t_{sj},t_{sj}+2^j-1]}(e_{\lambda_{c_s}}h)(x)
  =e_{u_{sj}}(x)\int_K D_j(x,y)e_{v_{sj}}(y)h(y)\dd\mu(y).
\end{equation}
Only the phase in \(y\) needs to vary slowly at the relevant scale.

\subsection{Summing the high frequencies locally}
We allow several rows of disjoint intervals. Different rows may use
overlapping families. Let \(\cI_r\) be the family in row \(r\), and
let \(e_r^{\,0}\) denote the \(r\)-th coordinate vector in the output
space \(\ell^2_r\). All arrays are finite. Index the anchored parts by
\(s\), write \(r(s)\) for the row and \(J_s\) for the set of indices
in that part. Let \(\cS_j\) consist of the anchors using scale \(j\).
For scalars \(z_s\) set
\[
 W_j z(x)=\sum_{s\in\cS_j}e_{r(s)}^{\,0} e_{u_{sj}}(x)z_s .
\]
For \(C\in\cD_j\), distinct starts in the same row are distinct multiples
of \(2^j\). Orthogonality on \(C\) and between output coordinates gives
\begin{equation}\label{eq:localparseval}
 \int_C\norm{W_j z(x)}_2^2\dd\mu(x)=\mu(C)\sum_{s\in\cS_j}|z_s|^2 .
\end{equation}
Consequently \eqref{eq:sup} implies
\begin{equation}\label{eq:weighted}
 \int_K |D_j(x,y)|\norm{W_j z(x)}_2^2\dd\mu(x)
 \le C_0\norm z_2^2 .
\end{equation}
In particular, for a measurable set \(E\) and a scalar kernel \(H(x)\)
dominated in modulus by \(|D_j(x,y)|+|D_j(x,y')|\),
Cauchy--Schwarz gives
\begin{equation}\label{eq:bridge}
 \int_E |H(x)|\norm{W_j z(x)}_2\dd\mu(x)
 \le (2C_0)^{\frac12}\norm z_2
       \biggl(\int_E |H(x)|\dd\mu(x)\biggr)^{\frac12}.
\end{equation}
This estimate is uniform in the number of anchors at scale \(j\).

\begin{proposition}[Synthesis in several rows]\label{prop:rows}
For each row assume that \(\cI_r\) consists of pairwise disjoint
intervals. Define
\[
 \cS g=\biggl(\sum_{I\in\cI_r}P_I g_{r,I}\biggr)_r .
\]
Then \(\cS\) has \(L^2(\ell^2)\) norm at most one, and
\begin{equation}\label{eq:rows}
 \norm{\cS g}_{L^{1,\infty}(\ell^2_r)}
 \le C\norm{g}_{L^1(\ell^2_{r,I})}.
\end{equation}
The associated strong bounds hold for \(1<p\le2\).
\end{proposition}
\begin{proof}
The \(L^2\) assertion follows by orthogonality within each row.
Consider the auxiliary operator on independent inputs \(h_s\)
\[
 U h=\sum_s e_{r(s)}^{\,0}P_{J_s}(e_{\lambda_{c_s}}h_s).
\]
Its \(L^2\) norm is at most one by the same orthogonality.
The anchor singletons give the kernel
\(z\mapsto\sum_s e_{r(s)}^{\,0}e_{\lambda_{c_s}}(x)z_s\), independent
of \(y\). By \eqref{eq:modulation} the rest of the kernel is the sum
of
\[
 A_j(x,y)z=D_j(x,y)\,W_j\bigl(V_j(y)z\bigr)(x),\qquad
 (V_j(y)z)_s=e_{v_{sj}}(y)z_s\quad(s\in\cS_j).
\]
Fix a cylinder \(C\in\cD_k\), with \(y,y'\in C\). If \(j\ge k\),
apply \eqref{eq:bridge} to each of the two kernels on \(K\setminus C\).
By \eqref{eq:tail},
\begin{equation}\label{eq:high}
 \int_{K\setminus C}\norm{(A_j(x,y)-A_j(x,y'))z}_2\dd\mu(x)
 \le C_2\kappa^{(j-k)/2}\norm z_2 .
\end{equation}
If \(j<k\), subtract first the Dirichlet kernels and then the diagonal
phase matrices. For the first difference apply \eqref{eq:bridge} to
\(H=D_j(\cdot,y)-D_j(\cdot,y')\) and use \eqref{eq:smooth}.
For the second use
\[
 \norm{(V_j(y)-V_j(y'))z}_2
 \le 2\pi Q_{j+1}|y-y'|\norm z_2
 \le C_3\frac{Q_{j+1}}{Q_k}\norm z_2
\]
and apply \eqref{eq:bridge} with \(H=D_j(\cdot,y')\). We get
\begin{equation}\label{eq:low}
 \int_K\norm{(A_j(x,y)-A_j(x,y'))z}_2\dd\mu(x)
 \le C_4\biggl(\sqrt{\frac{Q_j}{Q_k}}+\frac{Q_{j+1}}{Q_k}\biggr)\norm z_2 .
\end{equation}
Since \(Q_j/Q_k\le4^{j-k}\) for \(j<k\), the bounds
\eqref{eq:high} and \eqref{eq:low} sum uniformly in \(k\).
The full kernel of \(U\) satisfies \eqref{eq:integrated}.
Lemma~\ref{lem:cz} gives its weak \(L^1\) estimate.

For the part \(s\) of an interval \(I\) in row \(r\), take
\(h_s=e_{-\lambda_{c_s}}g_{r,I}\).
Then \(Uh=\cS g\) and
\(\norm{h(x)}_2\le\sqrt2\,\norm{g(x)}_2\) since an interval has at
most two anchors. This proves \eqref{eq:rows}. Interpolate with the
original \(L^2\) contraction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rubio}]
Use a single row in Proposition~\ref{prop:rows}. The adjoint of the
synthesis operator is \(f\mapsto(P_I f)_{I\in\cI}\) since each
\(P_I\) is self-adjoint. Duality gives \eqref{eq:rubio}.
Monotone convergence handles countable families.
\end{proof}

\section{Subdividing the levels}\label{sec:subdivide}

\begin{lemma}[Level square function]\label{lem:levels}
For every finite-dimensional Hilbert space \(H\) and \(1<p<\infty\),
\begin{equation}\label{eq:levelLP}
 \norm F_{L^p(H)}
 \asymp_p
 \biggl\|\biggl(\sum_{j\ge-1}\norm{P_{B_j}F}_H^2\biggr)^{\frac12}\biggr\|_p .
\end{equation}
The map on the right is also of weak type \((1,1)\), uniformly in \(H\).
\end{lemma}
\begin{proof}
At levels \(j\ge0\) the kernels are \(D_{j+1}-D_j\), and the constant
projection has kernel \(1\). For \(C\in\cD_k\), \(y,y'\in C\),
Lemma~\ref{lem:kernel} yields
\[
 \sum_{j\ge0}\int_{K\setminus C}|D_j(x,y)-D_j(x,y')|\dd\mu(x)
 \le C_5\biggl(\sum_{j<k}4^{j-k}+\sum_{j\ge k}\kappa^{j-k}\biggr)
 \le C_6 .
\]
For a finite set of levels the analysis operator and its adjoint are
\(L^2\) contractions. The displayed sum times two controls
\eqref{eq:integrated} for both operators, by the triangle inequality
and Hermitian symmetry. Lemma~\ref{lem:cz} and duality give the upper
bound for all \(1<p<\infty\), and the stated weak estimate. The reverse
bound follows by pairing with an \(H\)-valued polynomial \(G\),
writing \(\ip FG=\sum_j\ip{P_{B_j}F}{P_{B_j}G}\), and applying
Cauchy--Schwarz in \(j\) and the upper estimate at \(p'\).
Use Corollary~\ref{cor:density} and monotone convergence.
\end{proof}

\begin{lemma}[Several input functions]\label{lem:matrix}
For each \(r\), let \(\cI_r\) consist of at most \(M\) disjoint intervals.
For \(1<p<\infty\),
\begin{equation}\label{eq:matrix}
 \biggl\|\biggl(\sum_r\sum_{I\in\cI_r}|P_I f_r|^2\biggr)^{\frac12}\biggr\|_p
 \le C_p M^{(\frac1p-\frac12)_+}
 \biggl\|\biggl(\sum_r|f_r|^2\biggr)^{\frac12}\biggr\|_p .
\end{equation}
\end{lemma}
\begin{proof}
For \(p\ge2\) this is the dual of the strong estimate in
Proposition~\ref{prop:rows}. At \(p=2\) the norm is at most one.
To obtain a weak \(L^1\) bound use the same proposition with a
separate row for each pair \((r,I)\), containing only \(I\).
The input has a copy of \(f_r\) for each of its intervals and hence
pointwise norm at most \(\sqrt M\,(\sum_r|f_r|^2)^{1/2}\).
Interpolation between this weak bound and the \(L^2\) contraction
costs \((\sqrt M)^{2/p-1}\) for \(1<p<2\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cuts}]
For a finite family apply \eqref{eq:levelLP} to the vector
\((P_I f)_{I\in\cI}\). Since \(P_{B_j}P_I=P_{B_j\cap I}\),
\begin{align*}
 \norm{G_{\cI} f}_p
 &\lesssim_p
 \biggl\|\biggl(\sum_{j\ge-1}\sum_{I\in\cI}
        |P_{B_j\cap I}P_{B_j}f|^2\biggr)^{\frac12}\biggr\|_p\\
 &\lesssim_p M^{(\frac1p-\frac12)_+}
   \biggl\|\biggl(\sum_{j\ge-1}|P_{B_j}f|^2\biggr)^{\frac12}\biggr\|_p
 \lesssim_p M^{(\frac1p-\frac12)_+}\norm f_p .
\end{align*}
Here \(P_{\varnothing}=0\). The second step uses \eqref{eq:matrix}
with one row for each level and input \(P_{B_j}f\). Monotone convergence
gives the countable case. If the intervals partition the indices,
pairing with a polynomial \(g\) gives
\[
 |\ip fg|=\biggl|\sum_{I\in\cI}\ip{P_I f}{P_I g}\biggr|
 \le\norm{G_{\cI}f}_p\norm{G_{\cI}g}_{p'} .
\]
Apply \eqref{eq:upper} at \(p'\) and use density.

For optimality let \(L=2^j\) and set
\begin{equation}\label{eq:test}
 f_j=e_{b_{j+1}Q_j}D_j(\cdot,0)=\sum_{n\in B_j}e_{\lambda_n}.
\end{equation}
The \(L^1\) kernel bound and \(\norm{f_j}_\infty\le L\) give
\(\norm{f_j}_p\lesssim L^{1-1/p}\).
Conversely, \(\norm{f_j}_2^2=L\le\norm{f_j}_p\norm{f_j}_{p'}\)
gives the matching lower bound. Split \(B_j\) into its \(L\) singletons
and keep every other level intact. Then \(G_{\cI}f_j=\sqrt L\) everywhere.
Thus
\begin{equation}\label{eq:sharp}
 \frac{\norm{G_{\cI}f_j}_p}{\norm{f_j}_p}\asymp_p L^{\frac1p-\frac12}.
\end{equation}
Taking the largest power of two \(L\le M\) proves optimality of the
positive exponents. A single frequency forces a lower bound of one for
the other constants. The singleton family alone gives the same example
for the bound in terms of the total number of intervals.
\end{proof}

\begin{corollary}[Natural ordering]\label{cor:basis}
For \(1<p<\infty\), the increasing exponential system is a Schauder
basis of \(L^p(\mu)\). All interval projections satisfy a common
weak \((1,1)\) estimate.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:cuts} for one interval gives uniform \(L^p\) bounds.
The projections \(P_{[0,N-1]}\) eventually fix every polynomial, so
density yields convergence in \(L^p\). Each coefficient functional is
continuous by H\"older's inequality, and orthogonality gives uniqueness.
For the weak bound take one interval in \eqref{eq:weak}.
\end{proof}

\begin{remark}[Changing signs of the frequency digits]
Replacing \(b_i\) by \(\sigma_i b_i\), \(\sigma_i\in\{-1,1\}\),
preserves Theorem~\ref{thm:rubio} for bounded real frequency intervals.
Indeed, a signed level of length \(2^j\) is the unsigned one translated
by \(-\sum_{i\le j,\,\sigma_i=-1} b_i Q_{i-1}\). Any finite family of
bounded real intervals meets only a finite level of the signed spectrum.
To see this, a highest nonzero digit at position \(h\) gives absolute
frequency at least
\(Q_h-\sum_{i\le h}b_iQ_{i-1}\ge1+2\sum_{i\le h}Q_{i-1}\).
Choose one common level and conjugate all the projections by the same
unimodular modulation, intersecting the translated intervals with that
level. This argument does not require the signed spectrum to have a
least element.
\end{remark}

\section{Sharp multiplier estimates}\label{sec:mult}

Suppose \(m\) is constant on each of at most \(M\) consecutive pieces
of every \(B_j\), with independent choices on different levels. The
pieces form a partition \(\cP\) of \(\N_0\). Since
\(G_{\cP}(T_m f)\le\norm m_\infty G_{\cP} f\), the two inequalities
of Theorem~\ref{thm:cuts} give
\begin{equation}\label{eq:step}
 \norm{T_m f}_p\le C_p M^{d_p}\norm m_\infty\norm f_p,\qquad
 d_p=\biggl|\frac1p-\frac12\biggr|.
\end{equation}
Only one of the two inequalities contributes a positive power at each
\(p\). We apply \eqref{eq:step} first to H\"older symbols, then to symbols
of bounded \(r\)-variation.

\subsection{Approximation by the highest free digits}
Assume (F). Within \(B_j\) the leading digit is fixed. For \(0\le h\le j\)
let \(\cP_{j,h}\) be the partition into \(2^h\) consecutive pieces of
length \(2^{j-h}\), obtained by fixing the highest \(h\) free binary digits.
Order these digits from position \(j-1\) down to position \(0\).
If \(n,k\in B_j\) first differ at the \(h\)-th free digit in this order,
then
\begin{equation}\label{eq:gap}
 \frac{2}{q-1}q^{j-h}\le|\lambda_n-\lambda_k|
 \le q\,q^{j-h}.
\end{equation}
Indeed, the leading difference is at least \(q^{j-h}\) and the remaining
digits contribute at most \((q-3)(q^{j-h}-1)/(q-1)\) in modulus.
Each piece of \(\cP_{j,h}\) has frequency diameter at most \(q^{j-h}\).

On each \(B_j\) let \(m_h\) take the value of \(m\) at the first
point of each piece of \(\cP_{j,\min(h,j)}\), and set \(m_h(0)=m(0)\).
Then
\[
 \norm{m_h-m}_\infty\le\cA_\alpha(m)q^{-h\alpha}.
\]
The difference \(m_h-m_{h-1}\) has at most \(2^h\) pieces per level.
Thus, by \eqref{eq:step}, on every polynomial \(f\)
\[
 \norm{T_m f}_p\lesssim_{p,q,\alpha}
  \cA_\alpha(m)\norm f_p
   \biggl(1+\sum_{h\ge1}2^{hd_p}q^{-h\alpha}\biggr).
\]
The telescoping expansion is finite on each polynomial.
The series converges for \(\alpha>s_qd_p\). This proves the upper
bound in Theorem~\ref{thm:holder}.

\subsection{A critical symbol}
We give a construction that accumulates contributions on disjoint
spatial rings. A single scale of random signs would miss the failure
at equality.

\begin{lemma}\label{lem:lowerD}
In (F) there is \(c_q>0\) such that
\[
   |D_l(x,0)|\ge c_q\,2^l\qquad (x\in C_l(0),\ l\ge0).
\]
\end{lemma}
\begin{proof}
For \(x\in C_l(0)\), \(0\le x\le q^{1-l}/(2(q-1))\).
The \(i\)-th cosine argument in the absolute value of
\eqref{eq:D} is bounded by \(A q^{i-l}\), with
\(A=\pi(q-3)/(2(q-1))<\pi/2\).
Hence \(2^{-l}|D_l(x,0)|\ge\prod_{a\ge0}\cos(Aq^{-a})>0\).
The infinite product is positive since each factor is positive and
\(\sum_{a\ge0}(1-\cos(Aq^{-a}))<\infty\).
\end{proof}

\begin{proof}[Proof of necessity in Theorem~\ref{thm:holder}]
First take \(1<p<2\), put \(d=\frac1p-\frac12>0\), and let
\(\alpha_*=s_qd\). On a fixed level \(B_j\), \(j\ge1\), choose independent
fair signs \(\eps_{h,J}\), \(1\le h\le j\), \(J\in\cP_{j,h}\), and set
\begin{equation}\label{eq:criticalsymbol}
 m^{[j]}(\lambda_n)=\sum_{h=1}^j 2^{-hd}
          \sum_{J\in\cP_{j,h}}\eps_{h,J}\1_J(n).
\end{equation}
Set the symbol to zero on all other levels.
Its supremum norm is uniformly bounded. For a pair first differing at
the \(h\)-th free digit, the difference of the two symbol values is
at most \(2\sum_{a\ge h}2^{-ad}\lesssim_d2^{-hd}\).
Since \(2^{-hd}=q^{-h\alpha_*}\), \eqref{eq:gap} gives
\begin{equation}\label{eq:uniformcritical}
 \sup_{j,\,\eps}\cA_{\alpha_*}(m^{[j]})<\infty .
\end{equation}

Apply the multiplier to \(f_j\) of \eqref{eq:test}. For each \(J\in\cP_{j,h}\)
the polynomial \(P_J f_j\) is a modulation of \(D_{j-h}(\cdot,0)\)
by Lemma~\ref{lem:local}. The lower Khintchine inequality gives
\begin{equation}\label{eq:khintchine}
 \E_\eps |T_{m^{[j]}}f_j(x)|^p
 \gtrsim_p
 \biggl(\sum_{h=1}^j 2^{h(1-2d)}|D_{j-h}(x,0)|^2\biggr)^{\frac p2}.
\end{equation}
For each \(h\), use just the \(h\)-th summand on the ring
\(C_{j-h}(0)\setminus C_{j-h+1}(0)\).
The rings are disjoint, with respective masses \(2^{-(j-h)-1}\).
Lemma~\ref{lem:lowerD} and \(p(\frac12-d)=p-1\) yield
\begin{align*}
 \E_\eps\norm{T_{m^{[j]}}f_j}_p^p
 &\gtrsim_{p,q}\sum_{h=1}^j
  2^{hp(\frac12-d)}2^{(j-h)p}2^{-(j-h)}
 =j\,2^{j(p-1)} .
\end{align*}
Since \(\norm{f_j}_p\asymp_p2^{j(1-1/p)}\), some choice of signs gives
\begin{equation}\label{eq:blowup}
       \norm{T_{m^{[j]}}f_j}_p\gtrsim_{p,q}j^{1/p}\norm{f_j}_p .
\end{equation}
Fix such a choice separately on each \(B_j\) and combine the symbols
on their disjoint levels, assigning zero to any remaining frequency.
The resulting real symbol has finite \(\cA_{\alpha_*}\) by
\eqref{eq:uniformcritical}. Its action on \(f_j\) still satisfies
\eqref{eq:blowup}. The normalized diameters of the levels are bounded,
so this symbol also belongs to every class \(0<\alpha<\alpha_*\).

For \(2<p<\infty\) use the example for \(p'\). A bounded extension to
\(L^p\) would have an adjoint on \(L^{p'}\) agreeing with the same real
multiplier on polynomials, by orthogonality and density. This contradicts
\eqref{eq:blowup} at \(p'\). The \(p=2\) assertion follows by Parseval.
\end{proof}

\subsection{Variation of the symbol}
For \(1\le r<\infty\), write
\[
 V^r_{B_j}(m)=
  \sup_{\substack{n_0<\cdots<n_L\\ n_i\in B_j}}
  \biggl(\sum_{i=1}^{L}|m(\lambda_{n_i})-m(\lambda_{n_{i-1}})|^r
   \biggr)^{\frac1r},\qquad
 \cV_r(m)=\norm m_\infty+\sup_{j\ge0}V^r_{B_j}(m).
\]
Here and below the variation on a singleton is zero.

\begin{theorem}\label{thm:variation}
Under (F) or (M), for \(1<p<\infty\) and \(d_p<\frac1r\),
\[
 \norm{T_m f}_p\le C_{p,r}\cV_r(m)\norm f_p.
\]
If \(d_p\ge\frac1r\), there exists a real symbol of finite \(\cV_r\)
which fails to be an \(L^p\) multiplier, already in the quarter Cantor
case.
\end{theorem}
\begin{proof}
Normalize \(\cV_r(m)\le1\). On each level start with the first index
and keep its value up to, but excluding, the first index where the
difference from that value exceeds \(2^{-h}\). Repeat from each new
index. This gives a step approximation \(a_h\) with uniform error
at most \(2^{-h}\) and at most \(1+2^{hr}\) pieces per level, since
each jump between successive starting values contributes more than
\(2^{-hr}\) to the \(r\)-th power of the variation.
Apply \eqref{eq:step} to \(a_0\) and the successive differences, which
have \(O(2^{hr})\) pieces per level. The bound follows from
\(\sum_{h\ge1}2^{-h}2^{hrd_p}<\infty\) by passage to the limit on
polynomials.

For necessity take \(1<p<2\) and \(r_0=1/d_p\).
For each \(j\), choose \eqref{eq:criticalsymbol} as in \eqref{eq:blowup}.
In any increasing chain in \(B_j\), at most \(2^{h-1}\) successive
pairs first differ at the \(h\)-th free digit. Each such pair crosses
the midpoint of one of the \(2^{h-1}\) parent pieces, which the chain
can cross only once. Therefore
\[
 V^{r_0}_{B_j}(m^{[j]})^{r_0}
 \lesssim_p\sum_{h=1}^j 2^{h-1}2^{-hd_pr_0}\le j.
\]
Combine \(j^{-d_p}m^{[j]}\) on \(B_j\), \(j\ge1\), and set the
remaining values to zero. This symbol has bounded \(r_0\)-variation
on each level, while the norm ratios in \eqref{eq:blowup} are still
bounded below by a constant times \(j^{1/p-d_p}=\sqrt j\).
Variation decreases as \(r\) increases. Duality handles \(p>2\).
\end{proof}

\clearpage
\section{Scope of the estimates}\label{sec:scope}
For \(T_N=P_{[0,N-1]}\), Corollary~\ref{cor:basis} gives
\(\sup_N\norm{T_N f}_p\lesssim_p\norm f_p\).
Theorem~\ref{thm:rubio} also yields, for \(2\le p<\infty\),
\[
 \sup_{0\le N_0<\cdots<N_L}
 \biggl\|\biggl(\sum_{i=1}^L |T_{N_i}f-T_{N_{i-1}}f|^2
                         \biggr)^{\frac12}\biggr\|_p
 \le C_p\norm f_p ,
\]
where \(T_0=0\) and the supremum is over all finite strings.
Here the cut points are fixed before integration. The pointwise
supremum allows them to depend on \(x\). Bounding
\(\norm{\sup_{N\ge1}|T_Nf|}_p\) remains a separate problem.
The endpoint estimate \eqref{eq:weak} concerns synthesis.
For the square function itself, the singleton example
\eqref{eq:test} has output \(\sqrt{2^j}\) everywhere and uniformly
bounded input \(L^1\) norm, ruling out a uniform weak \(L^1\) estimate.

For the quarter Cantor spectrum the same test gives a constraint
on a possible variation estimate. If the pointwise \(r\)-variation of
\((T_N f)_{N\ge0}\) is bounded on \(L^p\), \(1<p<\infty\), take all
successive integer cuts from \(2^j\) to \(2^{j+1}\) and use \(f_j\)
from \eqref{eq:test}. Every increment has absolute value one. Therefore
\[
  2^{j/r}\le \norm{V^r(T_N f_j:N\ge0)}_p
             \lesssim_{p,r} 2^{j(1-\frac1p)} .
\]
In particular \(r\ge p'\) is necessary. Here the variation is the
supremum over all finite increasing strings of indices of the
\(\ell^r\) norm of the successive increments. This test leaves the
equality case undecided.

\end{document}